\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\supp}{\operatorname{supp}}
\title{Exact finite-data spectral aliases for a fixed-source Yukawa interaction with constrained positive nuclear charge}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026 (Rev. 1, AI and citation clarification)}
\begin{document}
\maketitle
\begin{abstract}
Can arbitrarily many but finitely many exact atomic energy levels, together with independently known exact nuclear charge moments, exclude a weak additional interaction? In a nonrelativistic one-electron central model with a uniform spherical nuclear reference charge, we prove that the answer is negative for every fixed finite selection of negative $s$-wave eigenvalues and even charge moments. For any nonempty interior radial interval, a single fixed nonzero compact neutron source and a fixed Yukawa range, every sufficiently small signed coupling can be concealed by a smooth charge perturbation supported in that interval. The charge stays positive, its total and specified moments are unchanged, and the electronic eigenvalues agree exactly, with their ordinal labels preserved. The decisive rank statement is local: squares of solutions of the interior quadratic Schr\"odinger equation at distinct energies are independent modulo all polynomials. A third-order squared equation, polynomial elimination and a Vandermonde inversion prove this for every positive nuclear radius. Compact Poisson controls implement the moment constraints exactly; a weighted Gram right inverse and analytic implicit function theorem then give the nonlinear equality. The exterior total potentials remain different. An independent rational Wronskian diagnostic probes terminating auxiliary oscillator modes. The conclusion concerns local identifiability in the stated model, not uniform coupling bounds, isotope-chain experiments, or relativistic many-body spectroscopy.
\end{abstract}
\noindent\textbf{Keywords:} inverse spectral problem; nuclear charge moments; Yukawa potential; local nonidentifiability; radial Schr\"odinger operator.
\section{Introduction}
Precision isotope-shift spectroscopy constrains extra interactions through departures from relationships among spectral lines. Nuclear structure also contributes to such departures: quadratic field shifts, deformation and multiple sources of nonlinearity have been considered in actual ytterbium measurements \cite{counts,figueroa,hur}. Generalized King linearity uses additional spectroscopic records to account for nuisance contributions in specified models \cite{berengut}. These findings motivate a distinct mathematical question about the information content of finite energy data when the nuclear charge shape is not restricted to a finite parameterization.

As a self-contained comparison, consider a linearized five-line isotope-shift model $y=N_5\eta+D\lambda$ with prescribed electronic factors, where $N_5=[F,G^{(2)},G^{(4)},G^{(6)},G^{(8)}]$ comprises five nuclear responses. If $N_5$ is invertible, setting $\Delta\eta=-N_5^{-1}D\,\Delta\lambda$ leaves $y$ exactly unchanged in that linear model. Positive finite-shell controls can realize small prescribed moment changes: use six distinct adjacent intervals in radius and a radial probability density uniform on each interval with strictly positive weights summing to one. Write the normalized even-moment matrix as $M_{kj}=(b_j-a_j)^{-1}\int_{a_j}^{b_j}r^{2k}\,\dd r$, $k=0,\ldots,4$. Any five ordered disjoint intervals give a nonsingular five-column minor: a nonzero polynomial in $r^2$ of degree at most four with zero integral average on each must have a root in each open interval, which is impossible. Thus normalized moment changes with first component zero have the exact right inverse $M^\top(MM^\top)^{-1}$, and small enough changes keep every weight positive. This is a conditional linear comparison, not measured electronic factors or a calibration of a real isotope chain. It need not respect independently fixed moments or nonlinear spectral constraints, and is not a premise of the theorem below.

Finite linear response matrices and positive finite-shell moment constructions can exhibit exact null directions, including when moments are inferred from the same spectra. Such a linear mechanism does not by itself survive the nonlinear eigenvalue problem, and it cannot establish a degeneracy when the moment values are measured independently and held fixed. We instead require equality of the actual individual labelled eigenvalues (stronger than equality of differences among them), with independently specified moments exactly at their reference values.

Local control of finitely many eigenvalues is established inverse-spectral methodology. In particular, Pol\'a\v{c}ik and Valdebenito \cite{polacik}, Lemma 3.4 of their author preprint, prove local surjectivity of radial eigenvalues using smooth localized potential perturbations under a local independence hypothesis for squared eigenfunctions. Their spectral derivatives, Gram argument and implicit function theorem are direct antecedents of our approach. Classical finite changes of spectral data and isospectral constructions also have a long history \cite{hochstadt,poschel}. Our contribution is the constraint-specific conjunction: explicit independence of the spectral rows \emph{modulo} the moment polynomials at every uniform-ball radius, physical compact Poisson realization with positive density, and exact cancellation of a fixed-source interaction in finite data despite its nonzero exterior. We make no priority claim for localized spectral controllability or for inverse spectral nonuniqueness generally.

\section{Model and main theorem}\label{sec:model}
Fix units in which the reduced radial kinetic energy is $-\partial_r^2$ and the exterior electrostatic electron energy is $-Z/r$. Let $Z,R>0$. A reference volume charge density (not a radial probability density) is
\begin{equation}
 \rho_0(r)=\frac{3Z}{4\pi R^3}\mathbf 1_{[0,R)}(r).
\end{equation}
Admissible charges are $\rho=\rho_0+\delta\rho$, where $\delta\rho\in C_c^\infty(0,R)$ is real, and $\rho$ is strictly positive inside the ball, zero outside it, and has total charge $Z$. The edge value is immaterial. The perturbation is smooth as a radial function on $\R^3$, but the reference density may jump at $R$. The normalized even moments are
\begin{equation}\label{eq:mom}
 M_k(\rho)=\frac{4\pi}{Z}\int_0^R r^{2k+2}\rho(r)\,\dd r,
 \qquad M_k(\rho_0)=\frac{3R^{2k}}{2k+3},\quad k=0,1,\ldots .
\end{equation}
Fix any finite set $K\subset\mathbb N_{>0}$; duplicate indices are redundant and $M_0=1$ is automatic. These are independent moment records at the reference values, not freely adjustable targets.

The electrostatic electron potential solves $\Delta V_\rho=4\pi\rho$ with $V_\rho(\infty)=0$, regular at zero. Spherical integration yields
\begin{equation}\label{eq:coul}
 V_\rho(r)=-4\pi\left[\frac{1}{r}\int_0^r s^2\rho(s)\,\dd s+
 \int_r^\infty s\rho(s)\,\dd s\right].
\end{equation}
In particular, for all admissible charges $V_\rho=-Z/r$ outside $R$. For the reference,
\begin{equation}\label{eq:v0}
 V_0(r)=\begin{cases}b+ar^2,&r\le R,\\-Z/r,&r\ge R,\end{cases}
 \qquad a=\frac{Z}{2R^3}>0,\quad b=-\frac{3Z}{2R}.
\end{equation}
The value and derivative match at $R$, so there is no surface delta charge.

Let $n\in C_c^\infty(\R^3)$ be a fixed radial, nonnegative and not identically zero neutron density, and $\mu>0$ fixed. Define
\begin{equation}
 Y(x)=\int_{\R^3}\frac{e^{-\mu|x-y|}}{|x-y|}n(y)\,\dd^3y .
\end{equation}
Overall sign and normalization conventions for the interaction are absorbed into a real coupling $\lambda$. The locally integrable kernel and compact smooth source make $Y$ bounded and smooth; $Y>0$ everywhere. If $r>\sup\supp n$ (radial support), direct angular integration gives
\begin{equation}
 Y(r)=\frac{4\pi e^{-\mu r}}{\mu r}
 \int_0^\infty s\,n(s)\sinh(\mu s)\,\dd s ,
\end{equation}
a strictly positive exterior. Neither $n$ nor $\mu$ changes between the two hypotheses.

The reduced radial operator, acting on $u$ rather than $u/r$, is
\begin{equation}\label{eq:H}
 H(\rho,\lambda)=-\partial_r^2+V_\rho+\lambda Y,
 \qquad D(H)=H^2(0,\infty)\cap H_0^1(0,\infty),
\end{equation}
in $L^2((0,\infty),\dd r)$. Let $J$ be any fixed finite set of distinct ordinal negative bound-state labels, not necessarily consecutive, and $E_j^0=E_j(\rho_0,0)$ for $j\in J$.

\begin{theorem}[Exact constrained finite-data alias]\label{thm:main}
For every fixed choice of $Z,R,K,J,n,\mu$ above and every nonempty open interval $I$ with $\overline I\subset(0,R)$, there exists $\epsilon>0$ and a real-analytic curve in a finite-dimensional subspace of $C_c^\infty(I)$, written $\lambda\mapsto h_\lambda$, with $h_0=0$, such that for each real $|\lambda|<\epsilon$,
\begin{equation}\label{eq:alias}
 \begin{aligned}
 \rho_\lambda&=\rho_0+\frac{1}{4\pi}\left(h_\lambda''+\frac{2}{r}h_\lambda'\right),\
 M_k(\rho_\lambda)&=M_k(\rho_0)\quad(k\in K),\\
 E_j(\rho_\lambda,\lambda)&=E_j^0\quad(j\in J).
 \end{aligned}
\end{equation}
The density is admissible and $V_{\rho_\lambda}=V_0+h_\lambda$. For nonempty $J$, the charge shapes are different for all sufficiently small nonzero $\lambda$. The total potentials differ outside both sources by $\lambda Y$. Thus the stated finite exact record cannot universally distinguish $\lambda=0$ from sufficiently small $\lambda\ne0$.
\end{theorem}

The quantifiers are for each fixed finite menu and fixed physical parameters, then a possibly menu-dependent open coupling interval, then every coupling in it. The case $J=\varnothing$ is immediate with $h_\lambda=0$; we prove the nonempty case below. Empty $K$ is allowed.

\section{Compact Poisson controls and exact moments}\label{sec:poisson}
For a real $h\in C_c^\infty(I)$ set $\delta\rho_h=\Delta h/(4\pi)$, where $\Delta h=h''+2h'/r$. The enclosed perturbing charge is
\[
 4\pi\int_0^r s^2\delta\rho_h(s)\,\dd s=r^2h'(r).
\]
Spherical electrostatics therefore gives a potential with derivative $h'$; the normalization at infinity fixes its potential to $h$. This holds throughout the half-line, including the collars at the origin and the nuclear edge. In particular $\delta\rho_h$ has zero net charge, no point or surface measure, and does not change the Coulomb exterior.

Write $Q_k=ZM_k$. Integration by parts twice, with no boundary contribution because $h$ and $h'$ vanish on collars, gives the exact identity
\begin{align}
 \delta Q_k
 &=\int_0^R r^{2k}(r^2h')'\,\dd r\notag\\
 &=-2k\int_0^R r^{2k+1}h'\,\dd r\notag\\
 &=2k(2k+1)\int_0^R r^{2k}h\,\dd r.\label{eq:poissmom}
\end{align}
For $k=0$ this is zero by the flux identity; for $k>0$ its coefficient is nonzero. Thus it is the monomial $r^{2k}$ in the $\dd r$ pairing that must annihilate $h$, not $r^{2k+2}$. These linear conditions enforce the original moments at \emph{all} amplitudes, not just to first order.

If $d=\inf I>0$, then
\[
 \|\delta\rho_h\|_\infty\le\frac{\|h''\|_\infty+2\|h'\|_\infty/d}{4\pi}.
\]
Requiring the right side to be less than $3Z/(8\pi R^3)$ ensures strict positivity inside the ball; the density is unchanged outside $I$. These particular Poisson controls suffice for our construction: no claim that they parameterize every admissible charge is needed.

\section{The actual spectral branches}\label{sec:spectrum}
The bounded real multiplication potential makes \eqref{eq:H} self-adjoint on the Dirichlet Laplacian domain. A bounded decaying multiplication function is relatively compact with respect to the free resolvent: its restriction to a finite interval gives a compact map by Rellich compactness, and the norm of the tail goes to zero. Thus the essential spectrum is $[0,\infty)$; negative eigenvalues are isolated and of finite multiplicity. Each is simple, since the radial second-order initial value problem with $u(0)=0$ determines a solution by its initial slope. A nonzero eigenfunction cannot have zero slope there.

There are infinitely many negative levels. For normalized smooth functions on disjoint intervals $[L,2L]$ given by scaled copies of a fixed test function, the kinetic expectation is $O(L^{-2})$ and the potential expectation is at most $-Z/(2L)+o(L^{-1})$. The Yukawa exterior is exponentially decreasing and compact Poisson controls are zero there. For sufficiently large disjoint intervals the span of any finite number of these functions has strictly negative quadratic form (cross terms vanish). The min-max principle yields at least that many negative eigenvalues. Accumulation is possible only at zero; no finite-box approximation is made.

For any fixed finite set of real controls $h_i$ put $h_\theta=\sum_i\theta_i h_i$ and consider
\[
 H(\theta,\lambda)=H_0+h_\theta+\lambda Y,\qquad H_0=H(\rho_0,0).
\]
This is an affine bounded perturbation of a common-domain operator. For each selected simple isolated $E_j^0$, choose a small disjoint contour excluding the remaining spectrum. In a complex neighborhood of zero the Neumann series of the resolvent converges uniformly on these contours. The Riesz projections $P_j(\theta,\lambda)$ are analytic and rank one by norm continuity. If $u_j$ is the normalized real reference eigenfunction then $P_j u_j$ is nonzero near the reference, and the eigenvalue can be obtained from the analytic ratio
\[
 \frac{\langle u_j,H(\theta,\lambda)P_j(\theta,\lambda)u_j\rangle}
 {\langle u_j,P_j(\theta,\lambda)u_j\rangle}
\]
(with the inner product linear in its second slot). The numerator is analytic by the contour resolvent formula for $HP_j$. For real parameters this is a real analytic simple eigenvalue. By min-max, ordinal negative levels move by at most $\|h_\theta+\lambda Y\|_\infty$. Shrinking to less than one third of the finite minimum relevant neighbor gaps and distances to threshold and contour boundaries retains each selected ordinal label, with no crossing or threshold loss. A uniform gap for the infinite spectrum is unnecessary.

Differentiate the eigenvalue equation at zero and take the inner product with $u_j$. Self-adjointness cancels the eigenvector derivative and yields
\begin{equation}\label{eq:hf}
 D_hE_j[h]=\int_I u_j^2h\,\dd r,\qquad
 \partial_\lambda E_j=\int_0^\infty u_j^2Y\,\dd r>0 .
\end{equation}
The reduced radial normalization is $\int_0^\infty u_j^2\,\dd r=1$; there is no extra $4\pi r^2$ in these derivatives. We now establish joint surjectivity of the energy and moment rows.

\section{Local polynomial-modulo-squares independence}\label{sec:rank}
\begin{lemma}\label{lem:rank}
On any connected nonempty open interval let $V(r)=b+ar^2$ with $a>0$. Let $u_1,\ldots,u_m$ be nontrivial real solutions of $u_j''=(V-E_j)u_j$ at pairwise distinct real energies $E_j$. If $\sum_j c_j u_j^2=P$ on the interval for any polynomial $P$, then all $c_j=0$ and $P=0$. Consequently the squares together with any finite collection of distinct monomials are linearly independent there.
\end{lemma}
\begin{proof}
For $w_j=u_j^2$,
\[
 w_j'=2u_ju_j',\quad w_j''=2(u_j')^2+2(V-E_j)u_j^2,
\]
and differentiation gives
\begin{equation}\label{eq:squared}
 w_j'''=4(V-E_j)w_j'+2V'w_j .
\end{equation}
Let $L=D^3-4VD-2V'$ and $S_\ell=\sum_j c_jE_j^\ell w_j$. Equation \eqref{eq:squared} implies $LS_\ell=-4S_{\ell+1}'$. If $S_0=P$ is polynomial, then $S_1'$ is polynomial on the interval because $L$ maps polynomials to polynomials. Integration on the connected interval gives a polynomial $S_1$, including its arbitrary constant. Iterating, $S_0,\ldots,S_{m-1}$ are polynomials. Their Vandermonde coefficient matrix $(E_j^\ell)_{0\le\ell<m,1\le j\le m}$ is invertible, so every $c_jw_j$ is polynomial.

If $c_j\ne0$, uniqueness for the second-order equation makes $w_j$ a nonzero polynomial on the interval. Let $A\ne0$ be its leading coefficient and $d\ge0$ its degree. Its equation
\[
 w_j'''-4(b-E_j+ar^2)w_j'-4arw_j=0
\]
has leading term $-4a(d+1)Ar^{d+1}$, impossible since $a>0$. This includes $d=0$. Lower coefficients and terms involving lower derivatives cannot contribute at that degree. Equality on an open interval is polynomial identity, hence a contradiction. All $c_j=0$ and $P=0$. Distinct monomials are independently linearly independent.
\end{proof}

This argument is strictly local, independent of boundary matching, regularity across the physical edge, normalization, and sign of the energies. It even permits arbitrary real solutions, not just origin-regular ones. Nodes, arbitrarily short intervals and exceptional auxiliary oscillator levels do not affect it. Distinct energies and a positive quadratic coefficient are essential to the stated argument; the result is not asserted for general smooth or constant potentials. In particular independence of the energy rows by themselves would not suffice: the lemma proves their independence \emph{jointly} with the polynomial moment rows. Dependence of squares can occur in other Sturm--Liouville settings \cite{mahar}; generic independence results \cite{privat,privaterratum} do not replace this deterministic local proof.

\section{Localized Gram construction and exact matching}\label{sec:ift}
Write $p=|K|$, $m=|J|$, and order the rows $f_1,\ldots,f_{p+m}$ as the moment polynomials $r^{2k}$ followed by $u_j^2$ (using a fixed ordering of the indices). Let $T_i h=\int_I f_i h\,\dd r$. Choose $\chi\in C_c^\infty(I)$ real, nonnegative and positive on a nonempty open subinterval. The matrix
\begin{equation}
 G_{i\ell}=\int_I\chi f_i f_\ell\,\dd r
\end{equation}
is strictly positive definite. Indeed, a zero quadratic form would force the continuous sum of rows to vanish on the positivity subinterval, contradicting Lemma~\ref{lem:rank} unless the coefficient vector were zero. All rows are smooth in the interior. The real smooth controls
\begin{equation}\label{eq:right}
 h_i(r)=\chi(r)\sum_{\ell=1}^{p+m}f_\ell(r)(G^{-1})_{\ell i}
\end{equation}
are compactly supported in $I$ and $Th_i=e_i$, an exact right inverse. Retain only the last $m$ directions, and let $h_\theta=\sum_{j=1}^m\theta_j h_{p+j}$. All moment rows vanish for every $\theta$, while the energy derivative on this slice at zero is the identity by \eqref{eq:hf}. Equations \eqref{eq:poissmom} and \eqref{eq:right} enforce the full physical homogeneous moment constraints.

Define
\[
 F(\theta,\lambda)=
 (E_j(H_0+h_\theta+\lambda Y)-E_j^0)_{j\in J}.
\]
The map is real analytic; at the reference point, $F(0,0)=0$ and $D_\theta F(0,0)=I_m$. The real analytic implicit function theorem gives a unique local analytic curve $\theta(\lambda)$ in this slice, with $\theta(0)=0$ and $F(\theta(\lambda),\lambda)=0$ on an open interval. This is exact nonlinear equality, not cancellation of a truncated field-shift expansion. Differentiating,
\begin{equation}
 \theta_j'(0)=-\int_0^\infty u_j^2Y\,\dd r <0 .
\end{equation}
In particular $\theta(\lambda)=O(|\lambda|)$ and $h_{\theta(\lambda)}\to0$ in every fixed $C^k$ norm. Shrink the coupling interval using the pointwise positivity bound in Section~\ref{sec:poisson} and the label conditions in Section~\ref{sec:spectrum}. Set $h_\lambda=h_{\theta(\lambda)}$. All assertions of \eqref{eq:alias} now follow, with exactly the stipulated charge and fixed source.

For nonempty $J$ the derivative vector is nonzero, so $\theta(\lambda)\ne0$ for sufficiently small nonzero $\lambda$. Because $Th_\theta=(0,\theta)$, $h_\lambda\ne0$. A compact radial $h$ with $\Delta h=0$ would be harmonic and zero by the collar conditions, so the charge shape changes. The two true total potentials differ beyond both supports by $\lambda Y$, which is nonzero. There is no overall energy shift, exterior electrostatic change or neutron-source fit. This completes the proof of Theorem~\ref{thm:main}.

\section{Interpretation, prior work and boundaries}
The data map $(\rho,\lambda)\mapsto((M_k)_{k\in K},(E_j)_{j\in J})$ has a nonconstant curve in the fibre of its zero-coupling reference data. Hence no decision rule based solely on these exact data can be correct on both the reference and all admissible alternatives. Every transition built solely as a difference of selected levels is likewise identical. This is a local obstruction to identification in a class, not a claim that every observed record is ambiguous or that a particular given large coupling can be hidden.

The localized Gram/IFT step is a physical application of the method in \cite{polacik}; its independence criterion is strengthened here by incorporating the additional moment rows in the explicit uniform-ball model. Classical inverse spectral results such as \cite{hochstadt,poschel} have different spectral information and admissible potential classes. Half-line inverse spectral-scattering uniqueness using a continuous spectral measure and additional discrete information \cite{aktosun} assumes a decay class excluding this Coulomb tail. Such results are not contradicted by the finite-data theorem. The literature comparison is targeted, not a comprehensive priority search.

\paragraph{Limitations.}
The theorem holds for each fixed finite menu with reference moment values, each fixed source/range, and each fixed interior interval. We do not bound the Gram condition number or the size of the analytic neighborhood uniformly in menus, source parameters or control intervals. Very high moment orders, a short interval or nearly coinciding energies can lead to ill-conditioned control. In particular the existence proof neither estimates an experimentally detectable coupling nor treats a fixed non-small coupling. All even moments on compact support determine the measure: polynomials in $r^2$ are dense in continuous functions on $[0,R]$ because $r\mapsto r^2$ is a homeomorphism onto $[0,R^2]$. Thus the all-moment case cannot be inferred by increasing finite menus, and infinitely many eigenvalue constraints are also outside the finite-dimensional IFT.

Additional nuclear assumptions (known charge profile, finite shape parameters, monotonicity, dynamics, or neutron-charge relations) can change the conclusion. We treat only the prescribed nonrelativistic $s$-wave one-electron radial operator, not other angular channels, finite nuclear mass, relativistic or many-electron Yb/Yb$^+$, or isotope chains. No instrument, actual measurement, finite experimental sensitivity, or evidence for a new interaction is asserted.

\section{Conclusion}
At a positive uniform-ball reference, every fixed finite set of even charge moments leaves enough local physical charge-shape freedom to absorb any sufficiently small fixed-source Yukawa coupling in any prescribed finite set of exact labelled $s$-wave energies. The decisive algebraic independence is local and all-radius; charge preservation is exact by Poisson integration, and nonlinear energy equality follows from the analytic implicit function theorem. The interaction remains physically present in the exterior. This is a constraint-specific finite-data nonidentifiability theorem, not a generic spectral-control priority claim or an experimental conclusion.

\appendix
\section{Independent auxiliary Kummer argument}\label{app:kummer}
For an alternative rank proof in a sufficient small-radius regime, extend the interior oscillator $b+ar^2$ analytically to the whole half-line. Set $\omega=\sqrt a$. Its Dirichlet energies are $b+(4n+3)\omega$, $n\ge0$, by odd full-line oscillator parity. In particular $b+3\omega>0$ iff $ZR<2$. The regular solution with slope one at the origin is
\[
 v_E(r)=r e^{-\omega r^2/2}{}_1F_1(\alpha_E;3/2;\omega r^2),
 \qquad\alpha_E=\frac{b+3\omega-E}{4\omega}.
\]
Substitution $z=\omega r^2$, $v_E=r e^{-z/2}p(z)$ reduces the equation to $zp''+(3/2-z)p'-\alpha_Ep=0$, $p(0)=1$. Every physical interior $u_j$ is a nonzero multiple of $v_{E_j}$. When $ZR<2$, every selected negative energy has $\alpha_E>0$; this is also true at $ZR=2$. The positive-axis Kummer asymptotics \cite{dlmf} give
\[
 v_E(r)\sim C_E e^{\omega r^2/2} r^{-1/2+(b-E)/(2\omega)},\qquad
 C_E=\frac{\Gamma(3/2)\omega^{\alpha_E-3/2}}{\Gamma(\alpha_E)}\ne0.
\]
An identity among squares and a polynomial on $I$ continues analytically in the \emph{auxiliary} oscillator. Divide by $e^{\omega r^2}$ and the largest remaining power of $r$ (corresponding to the smallest remaining $E$); take $r\to\infty$ to eliminate its coefficient. Iterate, then the polynomial vanishes. At general radii the growing coefficient vanishes for $\alpha_E=-n$, precisely the terminating oscillator energies; the all-growing proof is not applicable without handling those cases. Lemma~\ref{lem:rank} covers all of them directly. The physical negative-energy solutions decay in the Coulomb exterior; auxiliary continuation is not continuation of the physical potential.

\section{Deterministic algebraic replay}\label{app:replay}
The first accompanying checker verifies the exact Poisson and moment identities, squared equation, polynomial leading coefficient and Kummer reduction symbolically. It also computes exact rational jet minors for the origin-regular interior solution
\[
 u_E=\sum_{n\ge0}c_nr^{2n+1},\qquad c_0=1,\quad c_{-1}=0,\quad
 c_{n+1}=\frac{(b-E)c_n+ac_{n-1}}{(2n+3)(2n+2)}.
\]
The coefficient of $r^{2k}$ in the square is $\sum_{n=0}^{k-1}c_nc_{k-1-n}$. The monomial columns have Kronecker coefficients. Accumulate rank-increasing rows until full rank, then verify determinant and inverse exactly. Termination follows from Lemma~\ref{lem:rank}: nested kernels of the finite jet truncations would otherwise stabilize to a nonzero kernel giving an analytic relation near zero.

\begin{table}[htbp]
\centering
\caption{Exact rational jet diagnostics (the energy parameters are not certified atomic eigenvalues).}
\label{tab:jets}
\begin{tabular}{ccrrrl}
\toprule
$Z$ & $R$ & moments & energies & rank & selected powers\\
\midrule
1&1&3&3&6&2,4,6,8,10,12\\
1&8&3&3&6&2,4,6,8,10,14\\
2&$1/2$&5&5&10&2,4,6,8,10,12,14,16,18,20\\
2&4&3&3&6&2,4,6,8,10,12\\
1&2&0&2&2&2,4\\
\bottomrule
\end{tabular}
\end{table}
Table~\ref{tab:jets} gives all five default replay ranks. The fourth includes the exceptional extended-oscillator ground energy $-3/8$ ($b=-3/4,\omega=1/8$).

A second independently constructed exact diagnostic deliberately chooses three terminating modes simultaneously. For $Z=32,R=4$ one has $a=1/4,b=-12,\omega=1/2$. Let $n=0,1,3$, $E=b+(4n+3)\omega=-21/2,-17/2,-9/2$, respectively, and
\[
 u_n=rL_n^{(1/2)}(\omega r^2)e^{-\omega r^2/2}.
\]
Verify the oscillator equation by factoring the exponential. For $K=(1,3,8)$, take the Wronskian of $r^2,r^6,r^{16},u_0^2,u_1^2,u_3^2$ at $r=1$, with derivative orders $0,\ldots,5$, scaling each square column by $e^{\omega}$. The exact matrix is
\[
 \begin{pmatrix}
 1&1&1&1&1&25/144\\
 2&6&16&1&-1&-305/144\\
 2&30&240&-2&-6&749/72\\
 0&120&3360&-4&14&4435/72\\
 0&360&43680&14&76&-11083/36\\
 0&720&524160&14&-216&-15685/9
 \end{pmatrix}.
\]
Its determinant is exactly $8668290400/3\ne0$ (unscaled, multiply by $e^{-3/2}$). This independent certificate does not use origin jets or rank search. These are auxiliary modes, not matched physical atomic levels.

The same checker verifies compact moment-only controls: for any nonzero $g\in C_c^\infty(I)$ take $h=g^{(17)}\ne0$. Seventeen integrations by parts annihilate all three moment polynomials (and the constant). The explicit telescoping primitive for $r^{2k}h$ is
\[
 \sum_{j=0}^{16}(-1)^j (D^j r^{2k})D^{16-j}g .
\]
Its derivative equals $r^{2k}h$ when $2k\le16$. With sufficiently small amplitude, Section~\ref{sec:poisson} guarantees positivity and the exact constrained moments; this is not by itself a spectral alias.

\paragraph{Reproducibility.}
Both original algebra checkers accompany the source. A separate public runner invokes the first checker's unchanged symbolic and rational functions without its private-source authentication step, and runs the second unchanged. The complete proof is in this article. All diagnostics use exact arithmetic; they do not solve for actual atomic eigenvalues or certify a numerical IFT root. No formal proof assistant certification or Monte Carlo computation is claimed.

\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\bibliographystyle{unsrt}
\begingroup\small
\bibliography{J367_A_Rev1}
\endgroup
\end{document}